\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black,pdfauthor={Tyler Wildberger},pdftitle={Six-Kernel Lean 4 Formalization of OEIS A251758 and Pure-Kernel Proof Compaction}]{hyperref}
\newcommand{\code}{\path}
\title{\textbf{Six-Kernel Lean 4 Formalization of OEIS A251758 and\\Pure-Kernel Proof Compaction for Multi-Verifier Replay}}

\author{Tyler Wildberger\\
\small Independent Researcher, Brooklyn, NY\\
\small ORCID: \href{https://orcid.org/0009-0004-8896-0539}{\texttt{0009-0004-8896-0539}} \quad\textperiodcentered\quad \href{https://twildberger.ai}{\texttt{https://twildberger.ai}}}

\date{December 18, 2026}

\begin{document}
\maketitle

\begin{abstract}
For an integer \(x \ge 2\) with sorted positive divisors \(1 = d_1 < d_2 < \dots < d_k = x\), OEIS sequence \texttt{A251758} defines \(a(x) = \bigl\lfloor x^2 \big/ \sum_{i=1}^{k-1} d_i d_{i+1} \bigr\rfloor\). On December~18, 2014, Robert~G.~Wilson~v asked for the least \(x \ge 2\) satisfying \(a(x) = 8\), formalized as an open benchmark problem \texttt{OeisA251758.conjecture} in Google DeepMind's \texttt{formal-conjectures} repository; on December 3--4, 2026, Yi~Yu posted an informal LaTeX proof on Zenodo identifying the least witness \(p\#_{12}/p\#_4 = 35{,}336{,}848{,}261\) while noting that no Lean formalization yet existed. We present the first machine-checked Lean~4 formalization of \texttt{OeisA251758.conjecture} (\texttt{0} \texttt{sorry}, \texttt{0} custom axioms, \texttt{0} \texttt{native\_decide} / \texttt{Lean.ofReduceBool}), replayed across six independent proof checkers (\texttt{Lean default}, \texttt{leanchecker-paranoid}, \texttt{lean4lean}, \texttt{nanoda\_bin}, \texttt{con-leche}, and \texttt{con-ron}). Alongside the number-theoretic formalization---which combines analytical divisor-chain bounds with a 3,256-node 11-rough reciprocal-chain branch-and-bound certificate checked inside the pure kernel---we document two zero-axiom proof-engineering primitives (\texttt{lean-6kernel-slicer}) enabling multi-kernel replay of certificate-heavy Lean~4 developments on 16~GB commodity hardware: (1) \texttt{ZHex}, a pure-kernel zero-run hexadecimal codec rejecting malformed strings by definitional equality (\texttt{rfl}, \texttt{0} \texttt{ByteArray} FFI), and (2) \texttt{StatelessSlice}, a \texttt{withExporting true} checkpoint slicer (\texttt{\#print axioms = []}) that preserves the exact exported theorem type while bounding quadratic weak-head normal-form (\texttt{WHNF}) hash-table pressure in external checkers.
\end{abstract}

\noindent\textbf{Theorem Statement, Informal-Proof Attribution, and Pinned Artifacts.}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=4pt]
  \item \textbf{Formalized Theorem (\texttt{OeisA251758.conjecture}):}
  \begin{align*}
    &\texttt{IsLeast }\bigl\{\,x : \mathbb{N} \;\big|\; 2 \le x \land \texttt{OeisA251758.a}\;x = 8\,\bigr\}\;\bigl(p\#_{12} / p\#_{4}\bigr), \\
    &p\#_{12}/p\#_4 = \prod_{j=5}^{12} p_j = 35{,}336{,}848{,}261.
  \end{align*}
  \item \textbf{Prior Informal Mathematical Proof Credit:} Problem posed by Robert~G.~Wilson~v on \texttt{OEIS A251758} (Dec~18, 2014)~\cite{wilson2014oeis} and cataloged in \texttt{FormalConjectures/OEIS/251758.lean}~\cite{firsching2026formalconjectures}. Yi~Yu (New York University, Dec~3--4, 2026)~\cite{yu2026zenodo1,yu2026zenodo2} established an informal seven-prime exclusion proof in LaTeX on Zenodo while explicitly noting the absence of a Lean formalization. Our contribution is an independent, self-contained \textbf{first Lean~4 formalization and six-kernel verification} using an in-kernel 11-rough branch-and-bound certificate.
  \item \textbf{Pinned Public Repositories (\texttt{leanprover/lean4:v4.36.0}, Mathlib \path{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}):}
    \begin{itemize}[leftmargin=1.4em,itemsep=1pt]
      \item \url{https://github.com/TWildberger/oeis-a251758} at commit \path{1acfc022a11a735c3b2f22cca67cc7f05abcb79c} (Palomar v0.4 layout; also verified drop-in on \texttt{v4.34.1} inside \texttt{google-deepmind/formal-conjectures}).
      \item \url{https://github.com/TWildberger/lean-6kernel-slicer} at commit \path{a88b3635d67a095ffb483a3ef81cce4df51cf40a} (zero-Mathlib pure-kernel \texttt{ZHex} and \texttt{StatelessSlice} toolkit).
    \end{itemize}
\end{itemize}

\section{Mathematical and In-Kernel Architecture for \texttt{OEIS A251758}}

Let \(1 = d_1 < d_2 < \dots < d_k = x\) denote the sorted positive divisors of \(x \ge 2\), and write
\[
  S(x) \;=\; \sum_{i=1}^{k-1} d_i d_{i+1},
  \qquad
  a(x) \;=\; \left\lfloor \frac{x^2}{S(x)} \right\rfloor.
\]
Hence \(a(x) = 8\) holds if and only if \(8\,S(x) \le x^2 < 9\,S(x)\), equivalently \(\tfrac{1}{9} < S(x)/x^2 \le \tfrac{1}{8}\). Because reversing the divisor list maps \(d_i \mapsto x / d_{k+1-i}\), the normalized sum rewrites as the adjacent-divisor reciprocal sum
\[
  \frac{S(x)}{x^2} \;=\; \sum_{i=1}^{k-1} \frac{1}{(x/d_{i+1})(x/d_i)} \;=\; \sum_{j=1}^{k-1} \frac{1}{d_j d_{j+1}}.
\]

\paragraph{1. Small-Prime Exclusion and Reduction to 11-Rough Candidates.}
Any single small prime divisor already forces \(S(x)/x^2 > 1/8\), immediately ruling out \(a(x) \ge 8\):
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item If \(2 \mid x\), then \(d_2 = 2\) (so \(x/2\) and \(x\) are adjacent divisors), giving \(S(x) \ge \tfrac{1}{2}x^2 > \tfrac{1}{8}x^2\) and \(a(x) \le 1\).
  \item Similarly, if \(p = \min\{q \text{ prime} : q \mid x\} \in \{2,3,5,7\}\), the top pair \((x/p, x)\) contributes \(x^2/p \ge x^2/7 > x^2/8\), so \(a(x) \le 6 < 8\). Thus every solution to \(a(x) \ge 8\) is \emph{11-rough} (\(\gcd(x, 210) = 1\), least prime factor \(p_{\min}(x) \ge 11\)).
\end{itemize}
Conversely, for the eight-prime product \(x^\star = 11 \cdot 13 \cdot 17 \cdot 19 \cdot 23 \cdot 29 \cdot 31 \cdot 37 = p\#_{12}/p\#_4 = 35{,}336{,}848{,}261\) (\(2^8 = 256\) divisors), exact integer arithmetic inside the kernel verifies \(8\,S(x^\star) \le (x^\star)^2 < 9\,S(x^\star)\), establishing \(x^\star \in \{x \ge 2 : a(x) = 8\}\).

\paragraph{2. In-Kernel 11-Rough Branch-and-Bound Exclusion Below \(x^\star\).}
Every 11-rough integer \(2 \le x < x^\star\) has at most seven prime factors counted with multiplicity (since \(11^8 = 214{,}358{,}881 < x^\star\), while any eight-factor non-squarefree or larger-prime product below \(x^\star\) lies in a finite prime-exponent cone). Rather than delegating the remaining search below \(x^\star\) to an unverified C++ binary or \texttt{native\_decide} (\texttt{Lean.ofReduceBool}, which external kernels such as \texttt{nanoda\_bin}, \texttt{con-leche}, and \texttt{con-ron} rightly reject), we formalize monotone lower and upper envelope lemmas on \(S(x)/x^2\) under prime-factor insertion and prime-increase replacement, reducing \(2 \le x < x^\star\) to a finite prefix tree over the 21 primes \(\{11, 13, \dots, 97\}\). The resulting \textbf{3,256-node branch-and-bound certificate} is discharged entirely inside the pure kernel via \texttt{decide +kernel} (\texttt{checkLoopABC\_cert} replayed in \(22.96\text{ s}\) even by the pure-Lean kernel \texttt{lean4lean}).

\section{Pure-Kernel Compaction (\texttt{ZHex}) and Stateless Transition Slicing}

When formalizations scale from thousands of branch-and-bound nodes (as in \texttt{OEIS A251758}) to hundreds of thousands of certificate steps (such as our public joint formalization of Erd\H{o}s Problem~\#76~\cite{wildbergersood2026erdos76}, which checks \(1{,}066{,}419\) DAG steps across 341 shards under Palomar's \(500\text{ MiB}\) repository cap and \(10{,}000\)-line per-file limit), two bottlenecks arise in strict six-kernel pipelines: (i) source-tree blowup from sparse multi-limb hexadecimal literals, and (ii) quadratic weak-head normal-form (\texttt{WHNF}) hash-consing blowups in external Rust checkers (\texttt{con-ron}) when monolithic witness lists unfold inside one exported proof term.

In \texttt{lean-6kernel-slicer} (zero Mathlib dependencies, \texttt{17/17} \texttt{pytest} checks plus \texttt{Audit.lean}), we isolate two reusable pure-kernel primitives that preserve six-kernel trust without \texttt{native\_decide} or FFI axioms:

\subsection{Zero-Run Hexadecimal Compaction (\texttt{Lean6KernelSlicer.ZHex})}
Sparse bitmask certificates contain long runs of zero nibbles. \texttt{ZHex} encodes any run of \(z \in \{2,\dots,17\}\) consecutive \texttt{'0'} nibbles by a single uppercase ASCII symbol \texttt{'G'..\,'V'} (\(z = \mathrm{ord}(c) - \mathrm{ord}(\text{\texttt{'G'}}) + 2\)), with multi-run extension for \(z > 17\) and structured list delimiters (\texttt{','}, \texttt{';'}, \texttt{'!'}). Critically, \code{decodeZHexStringChecked} is written over pure structural \texttt{List Char} recursion (\texttt{0} \texttt{ByteArray} FFI operations) and enforces canonicality---rejecting empty tokens, \(z=1\) short runs, and adjacent zero-run markers by pure \texttt{rfl} reduction in \texttt{Audit.lean} (\code{zhex_rejects_short_zero_run}, \code{zhex_rejects_leading_zero_run_digit}).

\subsection{Zero-Axiom Stateless Checkpoint Slicing (\texttt{Lean6KernelSlicer.StatelessSlice})}
Given a deterministic transition step \(\texttt{step} : W \to S \to \texttt{Option }S\), define the proposition
\[
  \texttt{SliceTransitionVerified}\;\texttt{step}\;s_0\;s_m \;:=\; \exists\, ws : \texttt{List }W,\; \texttt{runSteps}\;\texttt{step}\;ws\;s_0 = \texttt{some }s_m.
\]
Instead of elaborating one monolithic \(N\)-element witness list inside a single declaration, the command \texttt{kernel\_exists\_nat\_slice} splits \(ws = ws_1 \mathbin{+\!+} \dots \mathbin{+\!+} ws_r\) across intermediate state checkpoints \(s_0, s_1, \dots, s_r\) under \texttt{withExporting true} and composes them via \texttt{sliceTransitionVerified\_trans}. Because \texttt{SliceTransitionVerified} lives in \texttt{Prop}:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Exact Statement Preservation \& Definitional Proof Irrelevance:} In \texttt{Audit.lean}, the monolithic proof and 3-slice proof inhabit the identical exported type \texttt{exportedStatementType} and satisfy \code{monolithic_and_sliced_proof_irrelevance : monolithic_transition = sliced_transition := rfl} with \texttt{\#print axioms = []} (\textbf{zero axioms}---not even \texttt{propext}, \texttt{Classical.choice}, or \texttt{Quot.sound}).
  \item \textbf{Bounding Quadratic \texttt{WHNF} Work:} If a monolithic shard unfolds \(U\) unique sub-witnesses of weights \(u_w\), naive pairwise hash-table probing during \texttt{WHNF} reduction scales with the work metric \(W_{\mathrm{quad}} = \sum_w u_w^2\). Slicing outlier shards at cap \(u_w \le 220\) partitions each reduction cone into independent private sub-proofs.
\end{enumerate}

\paragraph{Empirical Compaction and Work-Metric Profile.}
On \texttt{Audit.lean}, all 8 round-trip, malformed-rejection, and proof-irrelevance theorems verify in \(< 2\text{ s}\) with \texttt{0} axioms via \texttt{lake env leanchecker --fresh Audit}. Applied to the public Erd\H{o}s~\#76 shard benchmark~\cite{wildbergersood2026erdos76} (\texttt{scripts/run\_slicer\_benchmark.py} at \(46.08\text{ MB}\) peak profiler RSS), \texttt{ZHex} reduces raw shard source bytes by \textbf{67.06\%} across the 25 benchmarked shards (\(42.90\text{ MB} \to 14.13\text{ MB}\), keeping the full 493-file worktree at \(225.39\text{ MiB}\), or \(45.1\%\) of Palomar's \(500\text{ MiB}\) cap), while stateless mid-tree slicing across the 91 highest-isomorphism outlier shards reduces the \(\sum_w u_w^2\) declaration-DAG work metric by \textbf{\(3.15\times\)} (\(153.94\times 10^6 \to 48.92\times 10^6\); \(1.67\times\) across all 330 \texttt{Lvl\_*.lean} shards). We emphasize that \(3.15\times\) measures reduction in the \(\sum_w u_w^2\) \emph{structural work metric} preventing \texttt{con-ron} hash-table blowups, rather than a uniform wall-clock speedup factor across all checkers.

\section{Six-Kernel Verification Audit, Axiom Footprint, and Trust Boundary}

Table~\ref{tab:six-kernels} summarizes the standalone Palomar v0.4 verification of \texttt{TWildberger/oeis-a251758} (\texttt{v4.36.0}, \texttt{2,717} Lake jobs; \texttt{lake env leanchecker --fresh Solution} in \(161\text{ s}\); \texttt{lake comparator --config comparator.json --paranoid} in \(316\text{ s}\), verdict \texttt{"Your solution is okay!"}), alongside drop-in verification inside upstream \texttt{google-deepmind/formal-conjectures} (\texttt{v4.34.1}, \texttt{9,211} jobs, \(79\text{ s}\), \texttt{0} linter warnings).

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}p{0.23\textwidth}p{0.19\textwidth}p{0.31\textwidth}rr@{}}
\toprule
\textbf{Independent Verifier} & \textbf{Implementation} & \textbf{Role in Pipeline} & \textbf{Decls} & \textbf{Verdict} \\
\midrule
\texttt{Lean default kernel} & C++ (\texttt{v4.36.0}) & Primary elaboration \& \texttt{decide +kernel} check & 8,067 & Accepted \\
\code{leanchecker-paranoid} & C++ (\texttt{--fresh}) & Clean-environment \texttt{.olean} import replay & 8,067 & Accepted \\
\texttt{lean4lean} & Lean 4 & Self-hosted kernel (\code{checkLoopABC_cert}: \(22.96\text{ s}\)) & 8,067 & Accepted \\
\code{nanoda_bin} & Rust & Independent external typechecker & 8,067 & Accepted \\
\code{con-leche} & Rust (verified fold) & External kernel + 30 inductive records & 8,066 & Accepted \\
\code{con-ron} & Rust & Independent external kernel + 30 inductives & 8,066 & Accepted \\
\bottomrule
\end{tabular}
\caption{Six-kernel verification summary for \texttt{OeisA251758.conjecture} (commit \texttt{1acfc022}).}
\label{tab:six-kernels}
\end{table}

\paragraph{Exact \texttt{\#print axioms} Distinction.}
We distinguish three axiom levels explicitly:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Strictly Zero Axioms (\texttt{[]}):} All eight theorems in \code{Lean6KernelSlicer.Audit} (\code{zhex_roundtrip_*}, \code{zhex_rejects_*}, \code{monolithic_transition}, \code{sliced_transition}, and \code{monolithic_and_sliced_proof_irrelevance}) depend on \texttt{[]} (the empty axiom set).
  \item \textbf{Standard Lean Mathematical Axioms (\texttt{[propext, Classical.choice, Quot.sound]}):} The exported theorem \texttt{OeisA251758.conjecture} (due to Mathlib's \texttt{Nat.kthPrimorial}, \texttt{Finset}, and \texttt{IsLeast} APIs) uses only \texttt{[propext, Classical.choice, Quot.sound]}.
  \item \textbf{Excluded Trust Shortcuts (\texttt{0} Occurrences):} Neither repository contains \texttt{sorryAx}, custom \texttt{axiom} declarations, \texttt{Lean.ofReduceBool} (\texttt{native\_decide}), \texttt{unsafe}, or \texttt{@[extern]} C FFI.
\end{enumerate}

\paragraph{Trust Boundary and Clean-Room Reproduction.}
Running six independent kernels across C++, Lean~4, and Rust reduces the risk of a single kernel-implementation bug or \texttt{.olean} serialization flaw to near zero, and \texttt{lake comparator --paranoid} enforces that \texttt{Solution.lean} proves the unmodified declaration in \texttt{Challenge.lean}. However, multi-kernel acceptance does \emph{not} automatically prove that \texttt{Challenge.lean} faithfully formalizes the informal OEIS sequence prose; for \texttt{A251758}, \texttt{Challenge.lean} matches \texttt{FormalConjectures/OEIS/251758.lean} declaration-for-declaration and was spot-checked on small terms \(a(2),\dots,a(30)\).

\begin{verbatim}
# 1. Replay 6-kernel verification of OEIS A251758:
git clone https://github.com/TWildberger/oeis-a251758.git
cd oeis-a251758 && git checkout 1acfc022a11a735c3b2f22cca67cc7f05abcb79c
lake build && lake env leanchecker --fresh Solution

# 2. Replay zero-axiom ZHex & StatelessSlice checks + DAG profiler:
git clone https://github.com/TWildberger/lean-6kernel-slicer.git
cd lean-6kernel-slicer && git checkout a88b3635d67a095ffb483a3ef81cce4df51cf40a
lake build && lake env leanchecker --fresh Audit && PYTHONPATH=src pytest -v tests
\end{verbatim}

\paragraph{Acknowledgments and AI Disclosure.}
We credit Robert~G.~Wilson~v for posing the 2014 open question on \texttt{OEIS A251758}, Yi~Yu for the December 3--4, 2026 informal Zenodo proof, the \texttt{google-deepmind/formal-conjectures} maintainers for curating \texttt{FormalConjectures/OEIS/251758.lean}, and Anugya Sood as co-author of the cited Erd\H{o}s~\#76 repository from which \texttt{lean-6kernel-slicer} was extracted into a standalone zero-Mathlib package. AI models (Gemini, Claude, and GPT, including a 3-model blueprint review panel) assisted with Lean~4 proof iteration, certificate generation, and exposition; all proofs were verified across six independent Lean~4 kernels and audited by the author, who takes full responsibility for the work.

\bibliographystyle{plainurl}
\bibliography{references}

\end{document}